\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\ifdefined\pdftexversion
  \usepackage[expansion=false]{microtype}
\fi
\usepackage[letterpaper,margin=1.11in,headheight=14pt]{geometry}

\usepackage{xcolor}
\definecolor{ink}{RGB}{34,59,81}
\definecolor{teal}{RGB}{8,98,99}

\usepackage[colorlinks=true,linkcolor=ink,
            citecolor=teal,urlcolor=teal]{hyperref}

\newcommand{\sN}{\mathcal{N}}
\newcommand{\sR}{\mathcal{R}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\df}{:=}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\wh}{\widehat}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\title[Riesz means of order $1/2$]
{Strict Semiclassical Bounds for Riesz Means of Order $1/2$}
\hypersetup{pdftitle={Strict Semiclassical Bounds for Riesz Means of Order One Half},
  pdfauthor={Xiang He, Quanyu Tang, and Zuoqin Wang}}

\author{Xiang He}
\thanks{X. He is partially supported by the China Postdoctoral Science Foundation  (Grant No.~2024M761591) and the National Natural Science Foundation of China (Grant  No.~12601107).}
\address{Yau Mathematical Sciences Center\\
	Tsinghua University\\
	Beijing, 100084\\ P.R. China}
\email{x-he@mail.tsinghua.edu.cn}

\author{Quanyu Tang}
\thanks{Q. Tang is partially supported by the National Key Research and Development Program of China (Grant No.~2023YFA1010201).}
\address{School of Mathematical Sciences\\
	University of Science and Technology of China\\
	Hefei 230026, P.R. China}
\email{tangquanyu@mail.ustc.edu.cn}

\author{Zuoqin Wang}
\thanks{Z. Wang is partially supported by the National Natural Science Foundation of China (Grant No.~12571064).}
\address{School of Mathematical Sciences\\
	University of Science and Technology of China\\
	Hefei 230026, P.R. China}
\email{wangzuoq@ustc.edu.cn}

\begin{document}
\date{}

\begin{abstract}
We prove strict semiclassical bounds for the Riesz means of order 1/2 for both the Dirichlet and the Neumann Laplacians. As a consequence, we establish P\'olya's conjecture with strict inequalities for product domains of the form $(0,1) \times \Omega$, where $\Omega$ is any Euclidean bounded domain.  
\end{abstract}

\maketitle

\medskip
\begingroup
\setlength{\fboxsep}{6pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\small
\textbf{Status of this version.}
This is a preliminary draft.
We have reviewed the overall argument and are currently
refining the exposition.
The main theorem and its corollary have been formalized in Lean~4.
We plan to post a revised version of this paper on arXiv.
\end{minipage}%
}\par
\endgroup
\medskip

\section{Introduction}

By a domain we mean a nonempty connected open set.
Let $\Omega\subset\R^n$ be a bounded domain such that the embedding
$H^1(\Omega)\hookrightarrow L^2(\Omega)$ is compact. Denote the Dirichlet
and Neumann eigenvalues of the Laplacian on $\Omega$, counted with
multiplicity, by
\[
 0<\lambda_1(\Omega)<\lambda_2(\Omega)\leq\cdots,\qquad
 0=\mu_0(\Omega)<\mu_1(\Omega)\leq\cdots,
\]
respectively. For $\gamma>0$ and
$\lambda>0$, the corresponding Riesz means of order $\gamma$ are
\begin{equation}\label{riesz}
 \sR_\gamma^D(\Omega,\lambda)\df
 \sum_{j\geq1}(\lambda-\lambda_j(\Omega))_+^\gamma,\qquad
 \sR_\gamma^N(\Omega,\lambda)\df
 \sum_{j\geq0}(\lambda-\mu_j(\Omega))_+^\gamma,
\end{equation}
where $t_+=\max\{t,0\}$. For $\gamma\geq0$, let
\begin{equation}\label{semiclassical}
 L_{\gamma,n}
 =\frac{\Gamma(\gamma+1)}{(4\pi)^{n/2}\Gamma(\gamma+1+n/2)}.
\end{equation}

We write
$\sR^\#_\Omega(\lambda)=\sR^\#_{1/2}(\Omega,\lambda)$ for $\#=D,N$. Our main theorem is the following.

\begin{theorem}\label{half}
Let $\Omega\subset\R^n$, $n\geq1$, be a bounded domain such that
the embedding $H^1(\Omega)\hookrightarrow L^2(\Omega)$ is compact.
Then for every $\lambda>0$,
\begin{equation}\label{halfboth}
 \sR^D_\Omega(\lambda)
 < L_{\frac12,n}|\Omega|\lambda^{\frac{n+1}{2}}
 < \sR^N_\Omega(\lambda).
\end{equation}
\end{theorem}

By the Aizenman--Lieb principle~\cite{AL78}, Theorem~\ref{half} also
gives the strict inequalities
\begin{equation}\label{higher}
 \sR^D_\gamma(\Omega,\lambda)
 < L_{\gamma,n}|\Omega|\lambda^{\gamma+n/2}
 < \sR^N_\gamma(\Omega,\lambda)
\end{equation}
for every $\gamma>1/2$ and $\lambda>0$.

\subsection{Riesz mean}

Berezin~\cite{Ber72} and Li--Yau~\cite{LY83} independently
established two equivalent inequalities for the Dirichlet
Laplacian. Berezin's inequality states that for every
$\lambda>0$,
\[
 \sum_{j\geq1}(\lambda-\lambda_j(\Omega))_+
 \leq L_{1,n}|\Omega|\lambda^{1+\frac n2},
\]
while the Li--Yau inequality states that for every $k\geq1$,
\[
 \sum_{j=1}^k\lambda_j(\Omega)
 \geq \frac{n}{n+2}
 \frac{k^{1+2/n}}{(L_{0,n}|\Omega|)^{2/n}}.
\]
The two bounds are
equivalent by the Legendre transform. Kr\"oger~\cite{Kro92}
proved the corresponding Neumann inequality. See also
Laptev~\cite{Lap97} for a proof of both bounds in terms of
Riesz means.

Melas~\cite{Mel03} improved the Li--Yau inequality by adding a
positive term linear in $k$ involving the moment of inertia of
$\Omega$. See also Ilyin~\cite{Ily10} and Wang--Xie~\cite{WX26}.
Wang--Xia~\cite{WX11} obtained a correction in terms of the first
$n$ positive Neumann eigenvalues. For bounded convex domains,
Kova\v{r}\'{\i}k--Weidl~\cite{KW15} obtained a correction in terms
of the inradius. For planar polygons,
Kova\v{r}\'{\i}k--Vugalter--Weidl~\cite{KVW09} proved a lower
bound with a remainder of order $k^{3/2-\varepsilon(k)}$, where
$\varepsilon(k)\to0$ as $k\to\infty$.

Harrell--Hermi~\cite[(4.2)]{HH11} observed that Melas's estimate
allows one to replace $\lambda$ by $(\lambda-c_\Omega)_+$ on the
right-hand side of Berezin's inequality for all $\gamma\geq1$,
where $c_\Omega>0$. For $\gamma\geq3/2$,
Weidl~\cite{Wei08} and Geisinger--Laptev--Weidl~\cite{GLW11}
obtained geometric remainder estimates. On bounded convex domains,
Larson~\cite{Lar17} obtained a remainder of the correct order in
terms of $|\partial\Omega|$. For bounds depending only on
$|\Omega|$ at higher orders, see Geisinger--Weidl~\cite{GW10}.

Frank--Larson--Pfeiffer~\cite{FLP26} and Gan--Jiang--Lin~\cite{GJL26}
obtained quantitative improvements of both the Berezin--Li--Yau
and Kr\"oger inequalities. For complementary two-term bounds, see
Harrell--Provenzano--Stubbe~\cite{HPS21}.

The Aizenman--Lieb principle~\cite{AL78} extends the bounds at
order one to all higher orders with the semiclassical constants.
The elementary argument for passing to orders below one gives
weaker constants~\cite[Section~5.2]{Lap12}.
For cuboids, Gittins--Larson~\cite[Lemmas~4.4 and~4.5]{GL17}
obtained quantitative bounds for both boundary conditions at
every order $\gamma\geq0$.

On bounded Lipschitz domains, the two-term asymptotics of
Frank--Larson~\cite{FL20,FL25} imply both strict inequalities
for every fixed $\gamma>0$ and all sufficiently large $\lambda$.
In~\cite[Corollary~4.4]{FL26}, they proved that on each such domain
both semiclassical bounds hold for all $\lambda>0$ at some orders
below one. For bounded convex domains, these orders can be chosen
uniformly in each fixed dimension~\cite[Theorems~1.1 and~1.2]{FL26}.

These results, however, leave open the question of how far below one the Riesz exponents can be taken. Theorem~\ref{half} establishes the explicit exponent $1/2$ in all dimensions, without any convexity or boundary regularity assumptions.
\begin{remark}[Riesz means of order below $1/2$]
The strictness of the inequalities in Theorem~\ref{half} allows us
to go even below order $1/2$. Indeed, for every bounded
Lipschitz domain $\Omega$, there exists
$\varepsilon_\Omega>0$ such that \eqref{higher} holds for all
$\gamma\geq 1/2-\varepsilon_\Omega$ and all $\lambda>0$.
This follows by repeating the proof of
\cite[Corollary~4.4]{FL26} with $\gamma_1=1/2$ in place
of $\gamma_1=1$.

Moreover, for bounded convex domains in $\mathbb R^n$,
$\varepsilon_\Omega$ can be chosen to depend only on $n$.
Indeed, in the notation of \cite{FL26}, Theorem~\ref{half} gives
$\gamma_n^\#\leq 1/2$ for every $n\geq1$ and
$\#\in\{D,N\}$. If equality held for some $n\geq2$, then
\[
  \gamma_n^\#=\frac12>
  \left(\gamma_{n-1}^\#-\frac12\right)_+.
\]
By \cite[Theorem~1.5(a)]{FL26}, equality in the
corresponding semiclassical inequality would be attained
at order $1/2$ on some bounded convex domain, contradicting
Theorem~\ref{half}. Thus $\gamma_n^\#<1/2$, and the assertion
follows from the Aizenman--Lieb principle.
\end{remark}

\subsection{P\'olya's conjecture for cylinders}\label{products}

At order zero the Riesz means reduce to the eigenvalue counting
functions
\[
 \sN^D_\Omega(\lambda)\df\#\{j\geq1:\lambda_j(\Omega)<\lambda\},
 \qquad
 \sN^N_\Omega(\lambda)\df\#\{j\geq0:\mu_j(\Omega)<\lambda\}.
\]
The famous conjecture of P\'olya~\cite{Pol54,Pol61} asserts that
for every $k\geq1$,
\begin{equation}\label{polya}
 \lambda_k(\Omega)\geq 4\pi^2
 \left(\frac{k}{\omega_n|\Omega|}\right)^{\frac2n}
 \geq\mu_k(\Omega),
\end{equation}
where $\omega_n$ denotes the volume of the unit ball in $\R^n$.
Equivalently, P\'olya's conjecture states that for every
$\lambda>0$,
\[
 \sN^D_\Omega(\lambda)
 \leq L_{0,n}|\Omega|\lambda^{n/2}
 \leq \sN^N_\Omega(\lambda).
\]

As an immediate consequence of Theorem~\ref{half}, we obtain
the following result.

\begin{corollary}\label{cylinder}
Let $\Omega\subset\R^n$ be as in Theorem~\ref{half}. Then for any
$a>0$, the cylinder $\Omega_a\df(0,a)\times\Omega$ satisfies
P\'olya's conjecture with strict inequalities. More precisely, for
every $k\geq1$,
\begin{equation}\label{strict}
 \lambda_k(\Omega_a)>
 4\pi^2\left(\frac{k}{\omega_{n+1}a|\Omega|}\right)^{\frac{2}{n+1}}
 >\mu_k(\Omega_a).
\end{equation}
\end{corollary}

Indeed, by separation of variables,
\[
 \#\{j:\lambda_j(\Omega_a)\leq\lambda\}
 \leq\frac{a}{\pi}\sR^D_\Omega(\lambda),\qquad
 \sN^N_{\Omega_a}(\lambda)
 \geq\frac{a}{\pi}\sR^N_\Omega(\lambda).
\]
Combining these inequalities with~\eqref{halfboth} and using
$\frac1\pi L_{\frac12,n}=L_{0,n+1}$, we obtain
\begin{equation}\label{countstrict}
 \#\{j:\lambda_j(\Omega_a)\leq\lambda\}
 <L_{0,n+1}|\Omega_a|\lambda^{\frac{n+1}{2}}
 <\sN^N_{\Omega_a}(\lambda).
\end{equation}
Taking $\lambda=\lambda_k(\Omega_a)$ and
$\lambda=\mu_k(\Omega_a)$ in the first and second inequalities,
respectively, yields~\eqref{strict}.

P\'olya~\cite{Pol54} originally posed the conjecture for planar domains.
In~\cite{Pol61}, he proved the Dirichlet inequality for domains
which tile the plane and the Neumann inequality for regularly
tiling domains.
For the Neumann problem on general tiling domains, see
Kellner~\cite{Kel66} and Filonov~\cite{Fil20}.

For Euclidean balls, Filonov--Levitin--Polterovich--Sher~\cite{FLPS23}
proved the Dirichlet inequality in all dimensions and the Neumann
inequality in dimension two. The higher-dimensional Neumann case was
proved independently by Li~\cite{Li26a} and
Filonov--Levitin--Polterovich--Sher~\cite{FLPS26b}.
For the Dirichlet case on planar annuli, see
Filonov--Levitin--Polterovich--Sher~\cite{FLPS26a}.

A quantitative approach to P\'olya's conjecture was developed
by Jiang--Lin~\cite{JL26} for the Dirichlet case and
He--Jiang--Lin--Wang~\cite{HJLW26} for the Neumann case.
The main idea is to quantify the gap between the eigenvalue
counting function and the leading term in Weyl's law.
These quantitative estimates allow one to study the stability
of P\'olya's conjecture under the removal of sufficiently small
holes.

More recently, Tang--Wang~\cite{TW26a,TW26b} proved the strict
Dirichlet inequality for every bounded simply connected planar
domain and the strict Neumann inequality for every such domain
with Lipschitz boundary.

For product domains, Laptev~\cite{Lap97} proved that
if $\Omega_1\subset\R^m$, $m\geq2$, satisfies the Dirichlet part of
P\'olya's conjecture, then so does $\Omega_1\times\Omega_2$ for any
open set $\Omega_2$ of finite measure. For the Neumann analogue
under the same dimension assumption, see
Harrell--Stubbe~\cite{HS18,HS21}.
Without assuming that either factor satisfies P\'olya's
conjecture, He--Wang~\cite{HW26} proved that, under suitable
regularity assumptions on the boundaries of $\Omega_1$
and $\Omega_2$, the thin product $a\Omega_1\times\Omega_2$
satisfies both parts of P\'olya's conjecture for all
sufficiently small $a>0$.
For other recent progress on P\'olya's conjecture, see
\cite{FS23,GMWZ25,DS26,Li26b,Li26c,LZ26,Ji26,Bla26,Tan26}.

\subsection{Outline of the proof of Theorem~\ref{half}}

In dimension one the two inequalities follow by comparing Riemann
sums with an integral. For $n\geq2$, write $(x,y)\in\R\times\R^{n-1}$.
In both cases we use the identity
\begin{equation}\label{constants}
 L_{\frac12,n}|\Omega|\lambda^{\frac{n+1}{2}}
 =\frac14 L_{1,n-1}|\Omega|\lambda^{\frac{n+1}{2}}
 =\frac{|\Omega|}{4(2\pi)^{n-1}}
      \int_{\R^{n-1}}(\lambda-|\xi|^2)_+\dd\xi .
\end{equation}
The integral on the right comes from Fourier analysis in $y$.
The factor $1/4$ arises in quite different ways in the two proofs.

For the Neumann problem, we use finite sums of plane waves in $y$
with coefficients depending on $x$. The variational principle reduces
the problem to the first trace inequality for a one-dimensional
Schr\"odinger operator with a matrix potential. This gives a lower
bound for $\sR^N_\Omega(\lambda)$ for each translate of a frequency
lattice. Its average over a period cell is the semiclassical term.
Since the bound is not constant, some translate gives the strict
inequality.

For the Dirichlet problem, we first consider a bounded open set
and take $\lambda=1$. We extend the eigenfunctions by zero and
take the Fourier transform in $y$. Following the argument in
\cite[Sections~5--6]{OAI26}, we construct a path of real symmetric
matrices for which $\sR^D_\Omega(1)$ appears as a boundary term
upon integration in $x$. We use Brouwer's fixed point theorem to
choose linear combinations of the eigenfunctions so that the path
has the prescribed endpoints. It remains to prove an inequality on
each section of $\Omega$.

The difficulty is that multiplication by the characteristic function
of a section does not commute with the Fourier multipliers. We
separate the low and high frequencies and estimate the resulting
commutators. This leaves a remainder depending only on the section.
To prove its strict positivity on each section of positive measure,
we combine a one-dimensional integral inequality with the triangle
inequality for the symmetric differences of translates of the section.
Keeping this remainder allows us to retain strictness when passing
from bounded open sets to open sets of finite measure.

For related uses of transverse Fourier analysis in estimates for the
Dirichlet and Neumann counting functions, see~\cite[Proposition~5]{Bla26}
and~\cite[Section~3]{Tan26}, respectively.

In Section~\ref{prelim} we treat the one-dimensional case and prove
the optimality of the constants. In Section~\ref{neumann} we prove
the Neumann inequality. In Section~\ref{matrix} we reduce the
Dirichlet inequality to an estimate on a section, which we prove
in Sections~\ref{squares-sec}--\ref{scalar-sec}. Appendix~\ref{app:trace}
contains a proof of the trace inequality used in Section~\ref{neumann}.

\subsection*{Lean formalization}
We have fully formalized Theorem~\ref{half} and Corollary~\ref{cylinder} in
Lean~4 with \mbox{Mathlib} and \texttt{Lean-FunctionSpaces}.\footnote{Source
code at \url{https://github.com/QuanyuTang/polya-cylinders-formalization-Palomar}.}
In the \texttt{PolyaCylinders} namespace,
\href{https://github.com/QuanyuTang/polya-cylinders-formalization-Palomar/blob/fa448a5672ce13565eccb7d3eccff57ba6c0b0dd/PolyaCylinders/Real.lean#L76-L85}%
{\texttt{theorem\_half\_real}} and
\href{https://github.com/QuanyuTang/polya-cylinders-formalization-Palomar/blob/fa448a5672ce13565eccb7d3eccff57ba6c0b0dd/PolyaCylinders/Real.lean#L60-L73}%
{\texttt{theorem\_cylinder\_real}}
give~\eqref{halfboth} and~\eqref{strict}, respectively.
We also formalized both Dirichlet bounds for arbitrary nonempty open
sets $\Omega$ of finite measure and the optimality of both constants
in~\eqref{halfboth}.

\subsection*{Statement on AI usage}

We first established the Dirichlet inequality in~\eqref{halfboth} through extended, iterative discussions with GPT-5.5~Pro, GPT-5.6~Pro, and GPT-6~Pro. We subsequently found that GPT-6.3~Astra~Pro could autonomously prove the corresponding Neumann inequality in its variational form for arbitrary nonempty bounded open sets. GPT-6.3~Astra assisted in simplifying both proofs and preparing an initial draft of the manuscript. Gemini Helium assisted with the Lean~4 formalization of Theorem~\ref{half} and Corollary~\ref{cylinder}, and Codex contributed additional proofs in Lean.

\section{The one-dimensional case and sharpness of the constants}\label{prelim}

We first prove Theorem~\ref{half} for $n=1$. Let $I$ be an interval of
length $b$. The Dirichlet and Neumann Riesz means are respectively the
right and left endpoint sums, with mesh size one, of the function
\[
             s\longmapsto (\lambda-\pi^2s^2/b^2)_+^{1/2},
             \qquad s\geq0 .
\]
This function is strictly decreasing on its positive set. Consequently,
\[
 \sR^D_I(\lambda)<\int_0^\infty
 (\lambda-\pi^2s^2/b^2)_+^{1/2}\dd s
 =\frac{b\lambda}{4}<\sR^N_I(\lambda).
\]
The Dirichlet estimate on any nonempty open set of finite measure follows by
summing over its components.

To see the optimality in all dimensions, take $Q_b=(0,b)^n$ and let
$b\to\infty$. The Dirichlet and Neumann spectra are given by
$\pi^2|j|^2/b^2$ with positive and nonnegative integer coordinates,
respectively. For either boundary condition $\#=D,N$, Riemann sums give
\[
 \lim_{b\to\infty}\frac{\sR^\#_{Q_b}(\lambda)}{|Q_b|}
 =\frac1{(2\pi)^n}\int_{\R^n}(\lambda-|\xi|^2)_+^{1/2}\dd\xi
 =L_{\frac12,n}\lambda^{\frac{n+1}{2}}.
\]
The same argument applied to the characteristic function of a ball
gives the optimality of the leading constant in \eqref{countstrict}.

\section{The Neumann inequality in Theorem \ref{half}}\label{neumann}

Throughout this section we assume $n\geq2$. We start with the
following one-dimensional inequality for matrix potentials.

\begin{lemma}\label{trace-lemma}
Let $U$ be a bounded, compactly supported, measurable Hermitian
$M\times M$ matrix potential on $\R$. Let
$H=-\partial_x^2 I_M+U$ on $L^2(\R;\C^M)$. Then
\begin{equation}\label{eq:trace}
 4\Tr H_-^{1/2}\geq-\int_\R\tr U(x)\dd x,
 \qquad H_-=(-H)_+ .
\end{equation}
\end{lemma}

Here $\Tr$ denotes the operator trace and $\tr$ denotes the matrix trace.
For smooth potentials, \eqref{eq:trace} follows from the first trace
identity of Laptev and Weidl \cite[(1.60), (1.63)]{LW00}. The potential
arising in our proof is in general only measurable and may change sign.
For completeness, we give a direct proof of Lemma~\ref{trace-lemma}
in Appendix~\ref{app:trace}.

\subsection{A family of test functions}
Write $n=m+1$ and denote a point in $\R^n$ by
$(x,y)\in\R\times\R^m$. Let
\[
 \Omega_x=\{y\in\R^m:(x,y)\in\Omega\}.
\]
Choose a cube $Q\subset\R^m$ with sides of length $b$ parallel to the
coordinate axes such that $\Omega\subset\R\times Q$. For any
$\theta\in\R^m$ and $\lambda>0$, let
\[
 \mathcal P_\theta=\{p\in\theta+(2\pi/b)\Z^m:|p|^2<\lambda\},
 \qquad F(\theta)=\sum_{p\in\theta+(2\pi/b)\Z^m}(\lambda-|p|^2)_+ .
\]

\begin{proposition}\label{shift}
For any $\theta\in\R^m$,
\begin{equation}\label{shift-est}
            4\sR^N_\Omega(\lambda)\geq\frac{|\Omega|}{b^m}F(\theta).
\end{equation}
\end{proposition}

\begin{proof}
We may assume $M\df\#\mathcal P_\theta>0$. For $p\in\mathcal P_\theta$,
let $\phi_p(y)=b^{-m/2}\e^{\ii p\cdot y}$. These functions are
orthonormal in $L^2(Q)$. For $f=(f_p)\in H^1(\R;\C^M)$ define
\[
 Tf=\left.\sum_{p\in\mathcal P_\theta}f_p(x)\phi_p(y)\right|_\Omega,
 \qquad
 U_{pq}(x)=(p\cdot q-\lambda)\int_{\Omega_x}
      \overline{\phi_p(y)}\phi_q(y)\dd y .
\]
Clearly $Tf\in H^1(\Omega)$, $\|Tf\|_{L^2(\Omega)}\leq\|f\|_{L^2(\R;\C^M)}$
and $U$ satisfies the assumptions of Lemma~\ref{trace-lemma}. We claim
that
\begin{equation}\label{formN}
 \int_\Omega\left(|\nabla Tf|^2-\lambda|Tf|^2\right)
 \leq\int_\R\left(|f'|^2+f^*Uf\right)\dd x .
\end{equation}
Indeed, replacing $\Omega_x$ by $Q$ in the integral of
$|\partial_x Tf|^2$ gives the upper bound $\int_\R |f'|^2\dd x$.
On the other hand, integrating $|\nabla_y Tf|^2-\lambda|Tf|^2$
on $\Omega_x$ gives precisely $f(x)^*U(x)f(x)$.

Let $s>0$. Adding $s\|Tf\|_2^2$ to the left hand side of
\eqref{formN} and $s\|f\|_2^2$ to the right hand side preserves
the inequality. On the spectral subspace of $H$ corresponding to
$(-\infty,-s)$, the right hand side is strictly negative for every
nonzero $f$. In particular, $T$ is injective on this subspace.
By the min-max principle,
\[
 \sN^N_\Omega(\lambda-s)\geq\#\{\text{eigenvalues of }H\text{ below }-s\}.
\]
Integrating against $\dd s/(2\sqrt{s})$ on $(0,\infty)$
and applying Lemma~\ref{trace-lemma}, we get
\begin{align*}
 4\sR^N_\Omega(\lambda)\geq4\Tr H_-^{1/2}
 \geq-\int_\R\tr U(x)\dd x
 =\frac1{b^m}\int_\R|\Omega_x|\dd x
      \sum_{p\in\mathcal P_\theta}(\lambda-|p|^2)
 =\frac{|\Omega|}{b^m}F(\theta).
\end{align*}
This completes the proof.
\end{proof}

\subsection{Proof of the strict inequality}
The function $F$ is continuous and periodic with respect to
$(2\pi/b)\Z^m$. Its average over a period cell is
\[
 \left(\frac b{2\pi}\right)^m
      \int_{\R^m}(\lambda-|p|^2)_+\dd p .
\]
We observe that $F$ is not constant. Indeed, in the ball
$|\theta|<\sqrt\lambda$ we may choose a point off the locally finite
family of spheres $|\theta+(2\pi/b)j|=\sqrt\lambda$, $j\in\Z^m$.
In a neighborhood of this point the set of active indices $j$ is fixed
and contains $0$. Hence $\Delta_\theta F=-2mM<0$ there.
It follows that for some $\theta$, $F(\theta)$ is strictly larger
than its average. By Proposition~\ref{shift} and \eqref{constants},
\[
 \sR^N_\Omega(\lambda)>
 \frac{|\Omega|}{4(2\pi)^m}\int_{\R^m}(\lambda-|p|^2)_+\dd p
 =\frac14 L_{1,m}|\Omega|\lambda^{1+\frac m2}
 =L_{\frac12,n}|\Omega|\lambda^{\frac{n+1}2}.
\]
This proves the Neumann part of Theorem~\ref{half}.

\section{A reduction of the Dirichlet problem to sections}\label{matrix}

In this section, let $\Omega$ be a bounded open set in $\R^n$, where
$n=m+1\geq2$. By scaling, it suffices to consider $\lambda=1$.
As in the Neumann case, we single out one variable $x$ and write
the other variables as $y\in\R^m$. In this case we work with
the zero extensions of the Dirichlet eigenfunctions. We will use
the same Fourier multipliers on every section $\Omega_x$.

\subsection{An inequality on a section}
We use the following convention for the Fourier transform in $y$,
\[
 \wh u(\xi)=\int_{\R^m}\e^{-\ii\xi\cdot y}u(y)\dd y,
 \qquad \dd\bar\xi=(2\pi)^{-m}\dd\xi .
\]
Let $C$ and $S$ be the Fourier multipliers on $L^2(\R^m)$ with symbols
\[
 C(\xi)=\sqrt{(1-|\xi|^2)_+},\qquad S(\xi)=\sqrt{(|\xi|^2-1)_+}.
\]
Thus $\|Su\|_2^2-\|Cu\|_2^2=\|\nabla u\|_2^2-\|u\|_2^2$
for $u\in H^1(\R^m)$. For operators we use $\|\cdot\|$ to denote
the Hilbert--Schmidt norm. In the Dirichlet argument, $\tr$ denotes
the trace on the Hilbert space in question, including finite-dimensional spaces.

Let $T$ be a real symmetric $N\times N$ matrix with spectrum in $(-1,1)$.
For $s\in[-1,1]$ let $\dd\mu_s=\dd s/\pi$ and define
\begin{equation}\label{fields}
 \begin{aligned}
 R_s(T)&=(I-2sT+s^2 I)^{-1},&
 q(T)&=\int_{-1}^1 R_s(T)\dd\mu_s,\\
 f(T)&=\int_{-1}^1\frac{R_s(T)-I}{s}\dd\mu_s,&
 M(T)&=2q(T).
 \end{aligned}
\end{equation}
The integrand defining $f$ is understood by continuity at $s=0$.
We will often omit the argument $T$. Direct differentiation gives
$Df(T)[H]=2\int_{-1}^1 R_sHR_s\dd\mu_s$.

Let $A:L^2(\R^m)\to\R^N$ be an operator whose rows are real functions
in $H^1(\R^m)$. We use its complexification when taking the Fourier
transform. Throughout the proof, $AS$ denotes the bounded extension
$(SA^*)^*$. In particular, products such as $(AS)P$ are well defined
for any orthogonal projection $P$ on $L^2(\R^m)$. Put
\[
 K=K(T,A)\df\int_{-1}^1 R_sACA^*R_s\dd\mu_s .
\]
Since $C$ is bounded, the formula for $K(T,A)$ extends continuously
to operators $A$ with rows in $L^2(\R^m)$.

\begin{lemma}[Section inequality]\label{section}
Let $P$ be multiplication by the indicator of a measurable
set $D\subset\R^m$ of finite measure. If $A=AP$, then
\begin{equation}\label{field}
 \|PC\|^2-\|AC\|^2+\|AS\|^2+\|KA\|^2-\|fACP\|^2\ \geq\ \epsilon(D).
\end{equation}
Here $\epsilon(D)$ is independent of $T,A$, is positive if $|D|>0$,
and vanishes if $|D|=0$. It is measurable for measurable families of sections.
It is continuous with respect to $L^2$ convergence of the characteristic
functions. Moreover $M=(I-T^2)^{-1/2}$ and $KM+MK\geq0$.
\end{lemma}

We will prove Lemma~\ref{section} in
\S\S\ref{squares-sec}--\ref{scalar-sec}. We first show how it applies
to the Dirichlet eigenfunctions.

\subsection{A family of matrices associated with the eigenfunctions}
Let $N=\sN^D_\Omega(1)$ and assume $N>0$. Take real orthonormal
eigenfunctions $u_j$ corresponding to $\lambda_j=\lambda_j(\Omega)<1$,
extended by zero to $\R^n$, as the rows of $U(x)$. Write
\[
 \Lambda_0=\diag\big(\sqrt{1-\lambda_1},\ldots,\sqrt{1-\lambda_N}\big),
 \quad D_x=\Omega_x,\quad P_x=\ind_{D_x}.
\]
Fix an interval $(a,b)$ containing the projection of $\overline\Omega$
onto the $x$-axis. By slicing the zero extensions we have
$U\in H^1((a,b);L^2(\R^m)^N)$ and the rows of $U(x)$ belong to
$H^1(\R^m)$ for almost every $x$. In particular, $U$ has a continuous
representative vanishing at both endpoints. For any real symmetric matrix $B\geq0$ let $A(x)=BU(x)$. Since the gradient of a Sobolev function vanishes
almost everywhere on its zero set, we have $A=AP_x$ and $A'=A'P_x$
for almost every $x$.

Put $c=\tr\Lambda_0$, $0<\eta<c/N$ and $\rho=\sqrt{1-\eta^2/N^2}$.
For each $B$ as above let
\[
 G=B^2+\eta I,\qquad \Lambda=\frac{cG^{-1}}{\tr G^{-1}} .
\]
The choice of $\Lambda$ ensures that $\tr\Lambda=c$ and
\[
 \tr G\Lambda^2=\frac{c^2}{\tr G^{-1}}\leq\tr G\Lambda_0^2,
\]
where the inequality follows by applying Cauchy--Schwarz to
$G^{-1/2}$ and $G^{1/2}\Lambda_0$. Since $\int_a^b UU^*\dd x=I$,
the weak eigenfunction equations give
\begin{equation}\label{form}
 \begin{aligned}
 \int_a^b\big(\|A'\|^2+\|\Lambda A\|^2+\|AS\|^2-\|AC\|^2\big)\dd x 
 =\tr B^2(\Lambda^2-\Lambda_0^2)
 \leq\eta\tr(\Lambda_0^2-\Lambda^2)\leq\eta N .
 \end{aligned}
\end{equation}

The following construction is motivated by the matrix path argument
in \cite[Sections~5--6]{OAI26}. We use Brouwer's fixed point theorem
to choose $B$ so that the path has the prescribed endpoints.

\begin{lemma}\label{shoot}
There exist a positive definite matrix $B$ and a $C^1$ path of real
symmetric matrices $T(x)$, $-\rho I\leq T(x)\leq\rho I$, satisfying
\begin{equation}\label{ode}
 \eta T'=2\big(\Lambda-K(T,A)-\eta M(T)\big),\qquad
 T(a)=\rho I,\quad T(b)=-\rho I .
\end{equation}
Moreover, $B$ is bounded independently of $\eta$.
\end{lemma}

\begin{proof}
For each $B\geq0$, solve the initial value problem in \eqref{ode}
with $T$ on the right hand side replaced by its metric projection
onto $[-\rho I,\rho I]$ in the Hilbert--Schmidt norm. This projection
amounts to truncating each eigenvalue to $[-\rho,\rho]$. For fixed
$\eta$, the resulting vector field is continuous in $x,B$ and globally
Lipschitz in $T$, locally uniformly in $B$. The solution thus exists
on $[a,b]$ and $F(B)=T(b)+\rho I$ is continuous.

We first observe that $F(B)$ is positive definite on $\ker B$.
Indeed, the decomposition $\ker B\oplus(\ker B)^\perp$ is preserved
by the equation and hence by the solution. On $\ker B$, the matrix
$K$ vanishes and $\Lambda$ is a scalar multiple of the identity with
scalar $c/(\eta\tr G^{-1})\geq c/N>\eta$. The solution in this block
is scalar and remains positive, since its derivative at zero would
be positive.

Next, $R_s\geq I/4$ gives $\tr K\geq\tr(ACA^*)/(8\pi)$. Also, since
$C(\xi)\geq1-|\xi|^2$, we have
\[
 \int_a^b UCU^*\dd x\geq\Lambda_0^2+\int_a^b U'(U')^*\dd x
 \geq\Lambda_0^2 .
\]
Taking traces and integrating the differential equation, we obtain
\[
 \eta\tr F(B)\leq2\eta\rho N+2(b-a)c
                 -\frac{1}{4\pi}\tr(B\Lambda_0^2 B).
\]
Since $\tr(B\Lambda_0^2 B)\geq\lambda_{\min}(\Lambda_0^2)(\tr B)^2/N$
and $\Lambda_0>0$, we may choose $R$ independent of $\eta$ such that
$\tr F(B)<0$ whenever $\tr B=R$.

Apply Brouwer's fixed point theorem on the compact convex set
$\{B\geq0:\tr B\leq R\}$ to the continuous map
\[
 B\longmapsto h\,(B+F(B))_+,\qquad
 h=\frac{R}{\max\{R,\tr((B+F(B))_+)\}} .
\]
At a fixed point, any vector $v\in\ker B$ belongs to
$\ker(B+F(B))_+$, so that $v^*F(B)v\leq0$. This implies $B>0$ by
the first observation. It follows that $B+F(B)>0$ and
$F(B)=(h^{-1}-1)B\geq0$. Hence $\tr B<R$, which forces $h=1$.
Thus $F(B)=0$ and $T(b)=-\rho I$.

It remains to show that the truncation is inactive. Whenever an
eigenvalue of $T$ lies outside $[-\rho,\rho]$, the compression of
$T'$ to its eigenspace is nonpositive, since $K\geq0$ and
$\eta M(\pm\rho)=N\geq\|\Lambda\|_{\rm op}$. Thus the largest and smallest
eigenvalues have nonpositive derivatives almost everywhere on the
respective sets where they lie outside this interval. Using the initial condition
for the upper bound and the terminal condition for the lower bound
gives $-\rho I\leq T\leq\rho I$.
\end{proof}

\subsection{An integral estimate}
\begin{proposition}\label{intbound}
With the above notation, if $N>0$, then
\begin{equation}\label{pathcost}
 4\sR^D_\Omega(1)\leq 4L_{\frac12,n}|\Omega|
               -\int_a^b\epsilon(D_x)\dd x .
\end{equation}
\end{proposition}
\begin{proof}
Take $B$ and $T$ as in Lemma~\ref{shoot}. Since $KM+MK\geq0$ and
$\|A(x)\|$ is bounded independently of $\eta$, we have, for small $\eta$,
\begin{equation}\label{absorb}
 \begin{aligned}
 \|KA\|^2\leq\|(K+\eta M)A\|^2=\|(\Lambda-\eta T'/2)A\|^2
 \leq\|\Lambda A\|^2+\eta\|T'\|^2+O(\eta).
 \end{aligned}
\end{equation}
Indeed, if $\|A\|\leq C_0$, the last two terms in the expansion of
the square are bounded above by
$(\eta/2+\eta^2 C_0^2/4)\|T'\|^2+\eta c^2 C_0^4/2$, since
$\|\Lambda\|_{\rm op}\leq\tr\Lambda=c$.

By \eqref{fields}, \eqref{ode} and $A'=A'P_x$, we obtain
\begin{align*}
 \frac{\dd}{\dd x}\left(2\tr\Lambda T-\tr f(T)ACA^*
                  -2\eta\tr\arcsin T\right)
  =\eta\|T'\|^2-2\Re\tr (A')^* f(T)ACP_x .
\end{align*}
Here the derivative of $\tr\arcsin T$ is $\tr M(T)T'$.
Since $A(a)=A(b)=0$, integrating the above identity yields
\begin{align*}
 4\rho\tr\Lambda-4\eta N\arcsin\rho
 &\leq\int_a^b\big(\|A'\|^2+\|fACP_x\|^2-\eta\|T'\|^2\big)\dd x\\
 &\leq\int_a^b\big(\|P_x C\|^2-\epsilon(D_x)\big)\dd x+O(\eta),
\end{align*}
where we used \eqref{field}, \eqref{absorb} and \eqref{form} in
the last inequality. Notice that $\tr\Lambda=c=\sR^D_\Omega(1)$ for
every $\eta$ and that $\epsilon(D_x)\leq\|P_xC\|^2$ by taking $A=0$
in \eqref{field}. Letting $\eta\downarrow0$ and using
\[
 \int_a^b\|P_x C\|^2\dd x
 =|\Omega|\int_{|\xi|<1}(1-|\xi|^2)\dd\bar\xi
 =4L_{\frac12,n}|\Omega|,
\]
we complete the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{half} assuming Lemma~\ref{section}]
It remains to prove the Dirichlet inequality for $n\geq2$.
For a nonempty bounded open set $\Omega$ the assertion at $\lambda=1$ follows
from \eqref{pathcost}, since the set of $x$ for which $|D_x|>0$ has
positive measure. If $N=0$, the assertion is immediate.

Let now $\Omega$ be any nonempty open set of finite measure.
The embedding $H^1_0(\Omega)\subset L^2(\Omega)$ is compact. Indeed,
the Fourier transform of the zero extension restricted to a fixed ball
is Hilbert--Schmidt as an operator from $L^2(\Omega)$ to $L^2$ of that
ball, and the Fourier tails tend to zero uniformly on the form unit ball.
Put $\Omega_j=\Omega\cap B(0,j)$. By the min-max principle and the
density of $C_c^\infty(\Omega)$ in $H^1_0(\Omega)$, we have
$\lambda_k(\Omega_j)\downarrow\lambda_k(\Omega)$ for each $k$.

To retain strictness in the limit, we keep the last term of
\eqref{pathcost}. For almost every $x$, the section $D_x$ has finite
measure and $\ind_{(\Omega_j)_x}\to\ind_{D_x}$ in $L^2(\R^m)$.
By Lemma~\ref{section}, $\epsilon((\Omega_j)_x)\to\epsilon(D_x)$.
If $\lambda_1(\Omega)<1$, we may apply \eqref{pathcost} to $\Omega_j$
for all sufficiently large $j$. Fatou's lemma gives
\[
 4\sR^D_\Omega(1)+\int_\R\epsilon(D_x)\dd x
 \leq4L_{\frac12,n}|\Omega|.
\]
The integral is strictly positive. This proves the assertion at
$\lambda=1$, the case $\lambda_1(\Omega)\geq1$ being immediate.
The general case follows by applying the result to $\sqrt\lambda\,\Omega$
and using $\sR^D_{\sqrt\lambda\,\Omega}(1)=
\lambda^{-1/2}\sR^D_\Omega(\lambda)$.
\end{proof}

\section{Estimates on the Fourier transform of a section}\label{squares-sec}

We now turn to the proof of Lemma~\ref{section}. Throughout this
section $D$ is a measurable subset of $\R^m$ of finite measure and $P$ is the
orthogonal projection given by multiplication by $\ind_D$. Our aim
is to obtain a lower bound for the left hand side of \eqref{field}
which depends only on $\wh{\ind_D}$.

\subsection{An identity for divided differences}
Until the end of \S\ref{div-app}, all double integrals are taken over $(-1,1)^2$
with respect to $\dd\mu_s\,\mathrm d\mu_v$. Put $J=(1-sv)^{-1}$.
For any smooth function $\varphi$ on $[-1,1]$, we have
\begin{equation}\label{corner}
 \iint J\,\frac{\varphi(s)-\varphi(v)}{s-v}
 =\frac{\varphi(1)-\varphi(-1)}4 .
\end{equation}
The change of variables $s=\tanh(y+z)$, $v=\tanh y$ transforms
$J\dd\mu_s\dd\mu_v/(s-v)$ into $\dd y\dd z/(\pi^2\sinh z\cosh z)$.
The integral of the difference in $y$ is $z(\varphi(1)-\varphi(-1))$,
as is seen by integrating first on $[-b,b]$, translating by $z$ in
the first term and letting $b\to\infty$.
Fubini applies since the original integrand is bounded by a
constant times $J\leq 2/(2-|s|-|v|)$. Testing $\varphi(s)=s/(1+s^2)$
gives the factor $1/4$, as the left side becomes
$(\int d\mu_s/(1+s^2))^2$. Hence also $\iint J=1/2$ by testing
$\varphi(s)=s$.

Set $h_s=(R_s-I)/s$. Direct subtraction gives
\[
 J\,\frac{sR_s-vR_v}{s-v}=R_sR_v,\qquad
 \frac{h_s-h_v}{s-v}=h_s h_v-R_sR_v .
\]
Applying \eqref{corner} to $sR_s$ and $(1-s^2)h_s$, respectively,
and using
\[
 J\,\frac{(1-s^2)h_s-(1-v^2)h_v}{s-v}
 =\frac{h_s-h_v}{s-v}-J(sh_s+vh_v),
\]
we obtain
\[
 q^2=\frac{R_1+R_{-1}}4=\tfrac14(I-T^2)^{-1},\qquad
 f^2-q^2=2\iint J R_s-I .
\]

Since $q$ is positive definite, the first identity gives
$M=2q=(I-T^2)^{-1/2}$.

Next let $Y_s$ be any smooth real Hilbert space valued function.
Apply \eqref{corner} to $s\|Y_s\|^2$ and symmetrize to get
\begin{align}
 2\iint J\left\langle Y_s,\frac{sY_s-vY_v}{s-v}\right\rangle
 &=\iint J\langle Y_s,Y_v\rangle+\tfrac14\sum_\pm\|Y_{\pm1}\|^2 \notag\\
 &\geq\left\|\int Y_s\dd \mu_s\right\|^2
       +\tfrac18\|Y_1+Y_{-1}\|^2. \label{squares}
\end{align}
Since $(1-|sv|)^{-1}$ is integrable on $(-1,1)^2$, we may expand
$J$ in a geometric series and integrate term by term to obtain
\[
 \iint J\langle Y_s,Y_v\rangle=
 \sum_{j=0}^\infty\left\|\int_{-1}^1 s^jY_s\dd\mu_s\right\|^2 .
\]
Keeping only the term $j=0$ gives the desired inequality.

\subsection{Two applications of the identity}\label{div-app}
Fix $D,P,T,A$ as in Lemma~\ref{section}. Write $\mathcal D$ for the
left hand side of \eqref{field}. Let $Q=I-P$, $N_0=\|PCQ\|^2$ and
\begin{align*}
 H_0&=C^{1/2}PC^{1/2},\qquad X=C^{1/2}A^*q A C^{1/2},\\
 Z&=q A C^{1/2},\qquad V=Z^*Z,\qquad E=K A-q A C P .
\end{align*}
The operator $PC^{1/2}$ is Hilbert--Schmidt, with squared norm
$|D|\int C(\xi)\dd\bar\xi$. Thus $H_0$ is of trace class.
In the real Hilbert space of Hilbert--Schmidt operators take
\[
 Y_s=C^{1/2}A^*R_s A C^{1/2}-H_0
\]
in \eqref{squares}. The divided difference multiplied by $J$ is
$C^{1/2}A^*R_sR_v A C^{1/2}-JH_0$.

Write $D_0=ACA^*$ and $D_P=ACPC A^*$. Expanding the left hand
side of \eqref{squares} gives
\begin{align*}
 &2\iint\tr R_sD_0R_sR_vD_0-2\iint\tr(R_sR_v+JR_s)D_P
       +2\iint J\|H_0\|^2\\
 &\quad=2\tr KqD_0-\tr(I+f^2+q^2)D_P+\|H_0\|^2\\
 &\quad=\mathcal D-N_0+\|ACQ\|^2-\|E\|^2-\|AS\|^2 .
\end{align*}
Indeed, using $A=AP$ we have
\begin{align*}
 \tr KqD_0&=\Re\tr(KA)^*qACP,\\
 \|H_0\|^2&=\|PCP\|^2=\|PC\|^2-N_0,\\
 \tr(I+f^2+q^2)D_P&=\|ACP\|^2+\|fACP\|^2+\|qACP\|^2.
\end{align*}
Since $R_1+R_{-1}=4q^2$, the sum of the two endpoint values of
$Y_s$ is $4V-2H_0$. Thus we have, with $\alpha=2/\pi$,
\begin{equation}\label{deficit}
 \mathcal D\geq N_0-\|ACQ\|^2+\|E\|^2+\|AS\|^2+
       \|X-\alpha H_0\|^2+2\|V-H_0/2\|^2 .
\end{equation}
Finally take $Y_s=C^{1/2} A^*R_s u$ in \eqref{squares}, with
$u$ any real column. The left hand side is $2u^*Kqu$, while the two vectors
on the right hand side are $Z^*u$ and $4Z^*qu$. Since $M=2q$, we obtain
\begin{equation}\label{KM}
 MK+KM\geq 2ZZ^*+MZZ^*M,\qquad 2K\geq\pi ZZ^* ,
\end{equation}
the second inequality being just Cauchy--Schwarz in $s$.

In particular, $MK+KM\geq0$. It remains to show that the negative
term $-\|ACQ\|^2$ in \eqref{deficit} can be controlled while retaining
a strictly positive remainder when $|D|>0$.

\subsection{An estimate on the high frequencies}
Let $\beta=2/5$, $\kappa=3/4$ and $B_1=42(50I+M)^{-1}$. We have
$B_1^2\leq3I/4$ and claim that
\begin{equation}\label{pb}
 B_1K+KB_1\geq\tfrac52 ZZ^*,\qquad
 q^2B_1^2\leq M-I+\tfrac14 q+\tfrac9{50}q^2 .
\end{equation}
Indeed, by \eqref{KM} and Cauchy--Schwarz applied to
$50B_1Z+B_1MZ=42Z$, we obtain
\begin{align*}
 42(KB_1+B_1K)&=B_1(100K+MK+KM)B_1\\
 &\geq B_1[(50\pi+2)ZZ^*+MZZ^*M]B_1\\
 &\geq\frac{42^2}{1+50^2/(50\pi+2)}ZZ^*\geq105ZZ^*,
\end{align*}
where we used $\pi>157/50$. For the second inequality we may
treat $M\geq1$ as a scalar. Since
$(50+M)^2-104(24+M)=(M-2)^2$, we have $B_1^2\leq17/(M+24)$.
Using $q=M/2$, it suffices to observe that
\begin{align*}
 (9M^2+225M-200)(M+24)-850M^2
 =(M-1)\big(25(M-24)^2+2M^2\big)/3\geq0 .
\end{align*}

Let $L=\{\xi:|\xi|<1\}$ and $H=\{\xi:|\xi|>1\}$. We use the same
letters for the corresponding Fourier projections.
On the low frequency space put $R=LPL$, $J_1=R-R^2$ and
\[
 F_1=4J_1(I+3R)^{-1},\qquad D_1=C^{1/2}F_1 C^{1/2}.
\]
On the high frequency space put $G_1=I-\tfrac34 HPH$. Then
\[
 F_1=LPH G_1^{-1}HPL\leq I-R .
\]
In fact, $LPH G_1=(I+3R)LPH/4$ and $LPHPL=J_1$.
The inequality follows from $4R\leq I+3R$. Since $PL$ is
Hilbert--Schmidt, $R=(PL)^*PL$ is of trace class. The same is true
of $J_1,F_1$ and $D_1$, since $0\leq F_1\leq4R$.

Consider the row operator
$\big[\,\tfrac{\sqrt3}{2}HP,\ G_1^{1/2}\,\big]$.
Its product with its adjoint is the identity on the high frequency
space. Multiplying
\[
 \big[\,2B_1E/\sqrt3,\ B_1qACPH G_1^{-1/2}\,\big]
\]
by this adjoint gives $B_1KAH$, since $E=EP$. It follows from
$B_1^2\leq3I/4$ and \eqref{pb} that
\begin{align*}
 \|B_1KAH\|^2
 &\leq\|E\|^2+\tr B_1^2q^2 A C F_1 C A^*\\
 &\leq\|E\|^2+\|(M-I)^{1/2}ACQ\|^2 
  +\tr(X/4+9V/50)D_1 ,
\end{align*}
where for the term involving $M-I$ we used $F_1\leq I-R=LQL$
on the low frequency space. On the other hand, since $ASH=AS$,
\begin{align*}
 \|B_1KAH\|^2+\|AS\|^2
 \geq2\Re\tr(AS)^*B_1KA 
 =\tr(AS)^*(B_1K+KB_1)A .
\end{align*}
Using $ASA^*\geq0$, \eqref{pb} and $M=2q$, we conclude that
\begin{equation}\label{high}
 \begin{aligned}
 \|E\|^2+\|AS\|^2-\|ACQ\|^2
 \geq\tfrac52\tr(AS)^*ZZ^*A-2\tr A^*qACQC
             -\tr(X/4+9V/50)D_1 .
 \end{aligned}
\end{equation}

\subsection{The contributions from the two frequency regions}
To use the two squares of \eqref{deficit}, first note that $A=AP$ gives
\[
 N_0=\tfrac12\|[C,P]\|^2,\qquad
 2\tr A^*q A C Q C=\tr A^*q A[C,[C,P]] .
\]
With frequency measure $\dd\bar\xi$, the kernel of $P$ is
$p=p_{\xi\zeta}=\wh{\ind_D}(\xi-\zeta)$.
Put $a=C(\xi),\ b=C(\zeta),\ v=(a-b)^2/2$.
The double commutator has kernel $2vp_{\xi\zeta}$. On $L\times L$ write
$W_{\xi\zeta}=vp/\sqrt{ab}$, a Hilbert--Schmidt kernel since $p$ is bounded
and $1/a$ is integrable on the unit ball.
The contribution from $L\times L$ to $\tr A^*qA[C,[C,P]]$ is
$2\tr XW$. Completing the squares in \eqref{deficit}, we get
\begin{align*}
 &\|X-\alpha H_0\|^2+2\|V-H_0/2\|^2-2\tr XW
   -\tr(X/4+9V/50)D_1\\
 &\qquad\geq-2\alpha\tr H_0W-\|W\|^2
              -\tfrac14\tr(H_0+W+D_1/4)D_1 .
\end{align*}
Indeed, the two centers are translated by $W+D_1/8$ and $9D_1/200$,
respectively, and $\alpha/4+9/100\leq1/4$,
$1/64+81/20000<1/16$.

We claim that the last trace is at most $\|CPH\|^2$. Since
$2C^{1/2}(H_0+W)C^{1/2}=C^2R+RC^2$ and $F_1$ commutes with $R$,
\begin{align*}
 \tr(H_0+W+D_1/4)D_1
  \leq\tr C^2(RF_1+F_1^2/4)
  \leq\tr C^2J_1=\|CPH\|^2 .
\end{align*}
Here $\tr CF_1CF_1\leq\tr C^2F_1^2$ by Cauchy--Schwarz, and
$F_1\leq I-R$ gives $RF_1+F_1^2/4\leq(I+3R)F_1/4=J_1$.

For the mixed term, write $Au=\int A_\xi\wh u(\xi)\dd\bar\xi$
in terms of column vectors $A_\xi$, and similarly for $Z$.
On $L\times H$ put $h=S(\zeta)$ and $z=A_\zeta^*Z_\xi$, where
$Z_\xi=\sqrt a\,qA_\xi$. With respect to $\dd\bar\xi\dd\bar\zeta$,
\[
 \tr(AS)^*ZZ^*A=\iint_{L\times H}h|z|^2,
\]
and the two mixed parts of $\tr A^*qA[C,[C,P]]$ give
$2\Re\iint_{L\times H}a^{3/2}zp$. Completing the square in $z$ gives
\[
 \tfrac52 h|z|^2-2a^{3/2}\Re(zp)\geq-\beta a^3|p|^2/h .
\]
Since $N_0=\iint v|p|^2$ and
$\tr H_0W=\iint_{L\times L}v|p|^2$, combining the above estimates
with \eqref{deficit} and \eqref{high} yields
\begin{equation}\label{pairs}
 \begin{aligned}
 \mathcal D\geq\iint_{L\times H}(\kappa a^2-\beta a^3/h)|p|^2
 -\iint_{L\times L}\left[\left(\frac4\pi-1\right)v+
                          \frac{v^2}{ab}\right]|p|^2 .
 \end{aligned}
\end{equation}
These integrals converge by boundedness of $p$, local integrability
of the reciprocal square roots and integrability of $|p|^2$ in
$\zeta$ uniformly in $\xi$.
The integral involving $h|z|^2$ is finite since the rows of $A$
belong to $H^1(\R^m)$.

\section{An inequality for translations of a section}\label{red}

\subsection{Reduction to one dimension}
Recall that $|p_{\xi\zeta}|$ depends only on $\delta=\zeta-\xi$. For fixed
$\delta\ne0$ write $\xi=y+k s\,\delta/|\delta|$, where $y\perp\delta$,
$|y|<1$ and $k=\sqrt{1-|y|^2}$. Put $r=|\delta|/k$ and identify
$\delta^\perp$ with $\R^{m-1}$. For fixed $y$, the three factors
$a,b,h$ each scale by $k$, while $\dd\xi=k\dd s\dd y$. Thus the right
hand side of \eqref{pairs} is
\begin{equation}\label{lift}
 \int_{\R^m}|\wh{\ind_D}(\delta)|^2
   \left(\int_{|y|<1}k^3 F(r)\frac{\dd y}{(2\pi)^m}\right)\dd\bar\delta,
\end{equation}
where $\dd y$ is Lebesgue measure on $\delta^\perp$ and is understood
as a unit mass at zero if $m=1$. Here and in the next section let
$F=\kappa V-U-\beta T$, where $V,U,T$ are scalar functions of $r$.
For $-1<s<1$ write $a=\sqrt{1-s^2}$, $b=\sqrt{|1-(s+r)^2|}$ and
$v=(a-b)^2/2$. Then
\begin{align*}
 V(r)&=\int_{s+r>1}a^2\dd s
 =\begin{cases}
 r^2(1-r/3),&0\leq r\leq2,\\
 4/3,&r\geq2,
 \end{cases}\\
 T(r)&=\int_{s+r>1}\frac{a^3}{b}\dd s,\qquad
 U(r)=\int_{s+r<1}\left[\left(\frac4\pi-1\right)v+\frac{v^2}{ab}\right]\dd s .
\end{align*}

To estimate \eqref{lift} from below we use the following lemma, which
will be proved in \S\ref{scalar-sec}.

\begin{lemma}\label{scalar}
Let
\[
 \psi(u)=(1-u)_+^3(1+3u+u^2),\qquad
 G(w)=\frac4{15}\int_0^1(s+13s^3)\psi(w/s)\dd s .
\]
For $r>0$ and $w=r/2$ we have
\begin{equation}\label{compare}
 F(r)>H(w)\df1+G(w)-G(w/2)-\int_0^1G(tw)\dd t .
\end{equation}
\end{lemma}

\subsection{A positive measure associated with the section estimate}
\begin{proof}[Proof of Lemma~\ref{section} assuming Lemma~\ref{scalar}]
We first show that \eqref{lift} is nonnegative when $F(r)$ is
replaced by $H(r/2)$. Put
\[
 \Phi(u)=\int_{|y|<1}k^3\psi(u/k)\dd y,\qquad
 \Psi(u)=\int_{|y|<1}k^5\psi(u/k)\dd y .
\]
For $0\leq u\leq1$, making the change of variables $x=s+u$ gives
\begin{align*}
 \int_\R(1-s^2)_+(1-(s+2u)^2)_+\dd s
 =2\int_0^{1-u}\big[(1-u^2-x^2)^2-4u^2x^2\big]\dd x
 =\tfrac{16}{15}\psi(u).
\end{align*}
Both sides vanish for $u>1$. Thus integrating on lines parallel to $\delta$ gives
\[
 \tfrac{16}{15}\Psi(|\delta|)
 =\int_{\R^m}(1-|\xi|^2)_+(1-|\xi+2\delta|^2)_+\dd \xi.
\]
In particular $\Psi(|\delta|)$ is the cosine transform of a finite
positive measure by Plancherel's theorem.
To replace $k^5$ by $k^3$, integrate $\operatorname{div}_y(yk^5\psi(u/k))$.
Since $y\cdot\nabla_y k=-|y|^2/k$, this gives
$(5-u\partial_u)(\Phi-\Psi)=(m-1)\Psi$.
Solving from infinity and extending to $u=0$ by continuity yields
\[
 \Phi(u)=\Psi(u)+(m-1)\int_0^1t^4\Psi(u/t)\dd t.
\]
The formula also holds for $m=1$, since then $\Phi=\Psi=\psi$.

Since $G(0)=1$, the formula for $G$ and the cosine representation
of $\Phi$ give a finite positive measure $\nu$ on $\R^m$, of mass
$\int_{|y|<1}k^3\dd y$, such that
\begin{align*}
 \int_{|y|<1}k^3 G\left(\frac{|\delta|}{2k}\right)\dd y
 =\frac4{15}\int_0^1(s+13s^3)\Phi\left(\frac{|\delta|}{2s}\right)\dd s
 =\int_{\R^m}\cos(z\cdot\delta)\dd\nu(z).
\end{align*}
Let $\chi=\ind_D$. By Plancherel's theorem and the fact that $\chi$
takes only the values zero and one, we have
\begin{align*}
 \mathcal A(z)\df\int_{\R^m}|\wh\chi(\delta)|^2(1-\cos(z\cdot\delta))\dd\bar\delta 
 =\tfrac12\|\chi-\chi(\cdot-z)\|_{L^2}^2
  =\tfrac12\|\chi-\chi(\cdot-z)\|_{L^1}.
\end{align*}
Thus $\mathcal A(tz)+\mathcal A((1-t)z)\geq \mathcal A(z)$ for $0\leq t\leq1$ by the triangle inequality.
After replacing $F(r)$ by $H(w)$ in \eqref{lift}, the integral becomes
\[
 \frac1{(2\pi)^m}\int\left[\mathcal A(z/2)+\int_0^1 \mathcal A(tz)\dd t-\mathcal A(z)\right]\dd\nu(z)\geq0 .
\]
Indeed, the expression in brackets is the arithmetic mean of
$2\mathcal A(z/2)-\mathcal A(z)$ and
$\int_0^1[\mathcal A(tz)+\mathcal A((1-t)z)-\mathcal A(z)]\dd t$.
The use of Fubini's theorem is justified by
$\int|\wh\chi|^2\dd\bar\delta=|D|$ and finiteness of $\nu$.

We now take $\epsilon(D)$ to be the integral in \eqref{lift} with
$F$ itself. Since $\{0\}$ has measure zero, the strict inequality in
\eqref{compare} and Plancherel's theorem give $\epsilon(D)>0$ when
$|D|>0$. If $|D|=0$, then $\epsilon(D)=0$.

Finally, $0\leq\psi\leq1$ and $0\leq G\leq1$ on $[0,\infty)$, so
$-1\leq H(r/2)\leq F(r)\leq\kappa V(r)\leq1$. In particular, the
inner integral in \eqref{lift} is a bounded measurable function of
$|\delta|$. This proves measurability for measurable families of
sections by Fubini's theorem. Moreover, if $\ind_{D_j}\to\ind_D$
in $L^2(\R^m)$, then $|\wh{\ind_{D_j}}|^2\to|\wh{\ind_D}|^2$ in
$L^1(\R^m)$ by Plancherel's theorem and Cauchy--Schwarz. Consequently
$\epsilon(D_j)\to\epsilon(D)$, as asserted.
\end{proof}

\section{Proof of Lemma \ref{scalar}}\label{scalar-sec}

We first estimate the two integrals $U$ and $T$ in \S\ref{red}.
Recall that $\kappa=3/4$ and $\beta=2/5$. Put $w=r/2$,
$\ell=1-w$, and $c=5/36>(4/\pi-1)/2$. We use the elementary
bounds $157/50<\pi<22/7$ and $\log 2<7/10$.

\subsection{An upper bound for the first integral}
For $w\geq1$ we have $U=0$. If $0<w<1$, the integrand defining $U$
is symmetric about $s=-w$. On the half interval $s>-w$ put
\[
 s+w=P(z)=\sqrt{(1-wz)(1-w/z)},\qquad w<z<1 .
\]
Then $ab=w(1/z-z)$, $\dd s/(ab)=\dd z/(2zP)$ and $v=2w(z-w)$.
Using $(z-w)^2/(zP)=P\cdot(z-w)/(1-wz)$ and
$2v+v^2/(ab)=4w^2(s+w)^2/(ab)$ we obtain
\[
 U/r^2\leq cI_0+(1-c)I_1,
 \quad I_0=\int_w^1 P\,\frac{\dd z}z,\quad
 I_1=\int_w^1 P\,\frac{z-w}{1-wz}\dd z .
\]
By the arithmetic-geometric mean inequality, $P\leq1-w(z+1/z)/2$, so $I_0\leq-\log w-\ell+\ell^2/2$.
Writing $z=w+\ell t$ gives
\[
 I_1/\ell^2=\int_0^1
 \frac{t^{3/2}\dd t}{\sqrt{(w+\ell t)(1+w(1-t))}} .
\]
The right hand side is convex in $w$ by log-convexity of the integrand. Its values at $0,1$
are $1/2$ and $3\pi/4-2$ (set $t=1-\cos\theta$).
Thus $I_1\leq\ell^2(1/2-w/7)$ and
\[
 U/r^2\leq c(-\log w-\ell)+(1/2-31w/252)\ell^2.
\]

\subsection{An upper bound for the mixed integral}
For $0<w\leq1$, set $s=1-2wz$ to obtain
\[
 J(w)\df \frac{T}{r^2}=2\int_0^1\frac{z^{3/2}}{\sqrt{1-z}}\,
 \frac{(1-wz)^{3/2}}{\sqrt{1+w(1-z)}}\dd z.
\]
By dominated convergence the integral defines a continuous function
$J$ on $[0,1]$. For $0\leq w<1$ we may differentiate under the
integral sign. With $A=1-wz$ and $B=1+w(1-z)$ we have $A'B-AB'=-1$,
so
\[
 \partial_w^2(A^{3/2}B^{-1/2})=\tfrac34 A^{-1/2}B^{-5/2}.
\]
Since $A$ and $B$ are positive affine functions of $w$, the
right-hand side is log-convex and hence convex in $w$.
Integrating against the nonnegative weight
$2z^{3/2}/\sqrt{1-z}$ shows that $J''$ is convex on $[0,1)$. By Taylor's formula,
\[
 \frac{J(w)-J(0)-wJ'(0)}{w^2}=\int_0^1(1-t)J''(tw)\dd t,
 \qquad 0<w<1.
\]
Thus the quotient is convex on $(0,1)$ and extends continuously to
$[0,1]$ with endpoint values $J''(0)/2$ and $J(1)-J(0)-J'(0)$.

Substitution of $z=\sin^2\theta$ at zero gives
$J(0)=3\pi/4$, $J'(0)=-\pi$ and $J''(0)/2=9\pi/32$.
At one use $z=1-\cos\theta$ to get
$J(1)=2\int_0^{\pi/2}(1-\cos\theta)^2\cos\theta\dd \theta=10/3-\pi$.
Bounding the quotient by its endpoint chord gives
\begin{align*}
 \beta J(w) \leq\tfrac\pi{10}(1-w)(3-w+w^2/8)+\tfrac25 J(1)w^3 \leq\tfrac{11}{280}(24-32w+9w^2+w^3).
\end{align*}
Here we used $\pi<22/7$ in the first term and
$2J(1)/5<29/375<11/140$ in the second.
For $w\geq1$ put $u=1/w$. Then
\[
 wT=\int_{-1}^1 \frac{(1-s^2)^{3/2}}{\sqrt{(2+(s-1)u)(2+(s+1)u)}}\dd s .
\]
This is even in $u$ by reflection and convex on $[-1,1]$ by log-convexity
of the integrand. Its maximum is attained at the endpoints, so $wT\leq4J(1)$.

\subsection{The comparison}
For $0<w\leq1$, expand $\psi(u)=1-5u^2+5u^3-u^5$ on $[0,1]$ and integrate from
$s=w$ to one. This gives
\begin{align*}
 G(w)&=1+\frac{w^2}{9}(12\log w-68+144w-117w^2+32w^3),\\
 \frac{H(w)}{w^2}
 &=\frac59\log w+\frac13\log2-3+10w
       -\frac{767}{80}w^2+\frac{77}{27}w^3 .
\end{align*}
The logarithmic term in $H(w)$ cancels the one in the estimate of
$U(r)$, since $4c=5/9$. Using the bounds for $U,T$ and
$\log2<7/10$, we obtain
\begin{align*}
 \frac{F(r)-H(w)}{w^2}
 &\geq 3-2w-\tfrac{11}{70}(24-32w+9w^2+w^3)\\
 &\quad +\tfrac59\ell-\big(2-\tfrac{31}{63}w\big)\ell^2
  +3-\tfrac7{30}-10w+\tfrac{767}{80}w^2-\tfrac{77}{27}w^3\\
 &=\frac{(1-w)(2-5w)^2}{10}+\frac{38-160w+169w^2}{252}
 +w^2\Big(\frac{31}{1680}-\frac{16w}{945}\Big)\\
 &>0 .
\end{align*}
Indeed, $38\cdot169>80^2$ and $31\cdot9>16^2$.

For $w\geq1$ we have $G(w)=0$ and
\[
 \int_0^1G(tw)\dd t=\frac1w\int_0^1G(v)\dd v=\frac{44}{135w}.
\]
Since $G\geq0$, the estimate for $T$ gives
\[
 w(1-F(r))=\beta wT\leq\tfrac85(10/3-\pi)
              <\tfrac{44}{135}\leq w(1-H(w)).
\]
This proves \eqref{compare}, completing the proofs of
Lemma~\ref{scalar} and Theorem~\ref{half}.\hfill$\square$

\appendix
\section{Proof of Lemma \ref{trace-lemma}}\label{app:trace}
We prove \eqref{eq:trace} by a maximum modulus argument for
the transmission determinant. The calculation also checks that the
multiplicities are the spectral ones. In this appendix we denote the
matrix size by $p$. Let $\operatorname{supp}U\subset[-b,b]$.
For $k\in\C$ let $M(x,k)$ solve
\[
 -M''+UM=k^2 M,\qquad M(x,k)=\e^{-\ii kx}I_p\quad(x<-b).
\]
For $x>b$ and $k\ne0$ write
\[
 M(x,k)=\e^{-\ii kx}A(k)+\e^{\ii kx}B(k).
\]
The equation for $m_0(x,k)=\e^{\ii kx}M(x,k)$ is
\[
 m_0(x,k)=I_p+\int_{-b}^x
 \frac{\e^{2\ii k(x-y)}-1}{2\ii k}U(y)m_0(y,k)\dd y\quad(x\ge-b).
\]
The scalar kernel $\int_0^{x-y}\e^{2\ii kt}\dd t$ is entire in $k$.
On each compact subset of $[-b,\infty)\times\C$, the $n$th
iterated integral is bounded by $C^n/n!$ since the integration
variables are ordered. Thus the Volterra series converges locally
uniformly in $(x,k)$, and $m_0(x,\cdot)$ is entire.
Moreover, $M'(\cdot,k)$ is locally absolutely continuous.
Comparing coefficients for $x>b$ gives
\[
 A(k)=I_p-\frac1{2\ii k}\int_{-b}^b U(y)m_0(y,k)\dd y.
\]
Both $A$ and $B$ are analytic on $\C\setminus\{0\}$ with at most
a simple pole at zero. For $\operatorname{Im}k\geq0$ and $k\ne0$,
the scalar kernel is bounded by $1/|k|$, so
$m_0=I_p+O(|k|^{-1})$ on $[-b,b]$ as $|k|\to\infty$. Hence
\begin{equation}\label{eq:det}
 D(k):=\det A(k)=1-\frac1{2\ii k}\int_\R\tr U(x)\dd x+O(|k|^{-2})
\end{equation}
uniformly in the closed upper half-plane. For real $k\ne0$,
constancy of the Wronskian $M^*M'-M'^*M$ gives $A^*A-B^*B=I_p$.
Thus $|D(k)|\geq1$ on $\R\setminus\{0\}$. Since $1/D$ is meromorphic
at zero and bounded along the real axis, it extends holomorphically
across zero with modulus at most one there.

\subsection{Zeros and multiplicities}
A zero in the open upper half-plane gives a nonzero solution
$M(\cdot,k)v$ decaying at both ends, for $v\in\ker A(k)\setminus\{0\}$.
Self-adjointness forces $k=\ii\kappa$ with $\kappa>0$. Conversely every
eigenfunction at $-\kappa^2$ has this form by its behavior on the left.
By Neumann bracketing at $\pm b$, the negative spectral subspace
of $H$ is finite-dimensional. Indeed, the exterior Neumann operators
are nonnegative, and the interior Neumann operator on $(-b,b)$
is bounded below and has compact resolvent. Hence $D$ has only
finitely many zeros in the open upper half-plane.

Fix one such $\kappa$ and temporarily abbreviate
$A=A(\ii\kappa)$, $B=B(\ii\kappa)$ and
$\dot A=\partial_\alpha A(\ii\alpha)|_{\alpha=\kappa}$.
Let $u_v=M(\cdot,\ii\kappa)v$.
For $v\in\ker A$ the Wronskian of $u_v$ with $u_c$ for arbitrary
$c$ gives $(Bv)^*Ac=0$. The map $v\mapsto Bv$ is injective on
$\ker A$ by uniqueness from the right endpoint, so it maps
$\ker A$ onto $(\operatorname{ran}A)^\perp$.
For $w\in\ker A$ set
$z_w=\partial_\alpha M(\cdot,\ii\alpha)w|_{\alpha=\kappa}$.
Differentiating the equation yields
\[
 (u_v^* z_w'-u_v'^* z_w)'=2\kappa u_v^*u_w.
\]
The boundary expression vanishes at $-\infty$. At $+\infty$ only
the growing term $\e^{\kappa x}\dot A w$ in $z_w$ contributes, giving
$2\kappa(Bv)^*\dot A w$. Consequently
\[
 (Bv)^*\dot A w=\int_\R u_v^*u_w\dd x .
\]
The right side is a positive definite Gram form. Thus the projection
of $\dot A$ from $\ker A$ onto $(\operatorname{ran} A)^\perp$ is
invertible. In a basis starting with $r=\dim\ker A$ kernel vectors,
factor $\alpha-\kappa$ from each of the first $r$ columns of
$A(\ii\alpha)$. The resulting columns at $\kappa$ form a basis by
the preceding invertibility. This proves that the zero has order $r$.

\subsection{The maximum modulus principle}
List the zeros $\ii\kappa_j$ with these multiplicities. The function
\[
 g(k)=\frac{1}{D(k)}
      \prod_j\frac{k-\ii\kappa_j}{k+\ii\kappa_j}
\]
is holomorphic in the upper half-plane after filling the canceled
zeros. Its boundary modulus is at most one, and it tends uniformly
to one at infinity in the closed upper half-plane. The maximum
modulus principle on expanding half-disks gives $|g|\le1$. From
\eqref{eq:det}, as $\tau\to+\infty$,
\[
 g(\ii\tau)=1-\frac{1}{\tau}
 \left(2\sum_j\kappa_j+\frac12\int_\R\tr U(x)\dd x\right)
 +O(\tau^{-2}).
\]
The real coefficient in parentheses is nonnegative. This is precisely
\eqref{eq:trace}.\hfill$\square$

\end{document}